\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\DeclareFontFamily{T1}{lmtt}{\hyphenchar\font=-1}
\DeclareFontShape{T1}{lmtt}{m}{n}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{m}{it}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{m}{sl}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{m}{sc}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{bx}{n}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{bx}{it}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{bx}{sl}{<-> s*[0.82] ec-lmtt10}{}
\usepackage[british]{babel}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\renewcommand{\boldsymbol}[1]{\bm{#1}}
\usepackage{microtype,geometry,array,booktabs,enumitem,xcolor,url,placeins}
\usepackage[bottom]{footmisc}

\usepackage[pdfencoding=auto,hidelinks,bookmarksnumbered=true]{hyperref}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.0ex \@plus -0.9ex \@minus -.2ex}%
  {1.6ex \@plus.2ex}%
  {\normalfont\Large\bfseries\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.2ex \@plus -0.7ex \@minus -.2ex}%
  {1.0ex \@plus.2ex}%
  {\normalfont\large\bfseries\raggedright}}
\makeatother

\definecolor{anthrazit}{HTML}{35363B}
\hypersetup{
  pdftitle={Obstructions to \{1, 2\}-Underdispersion in Hofstadter's Q-Sequence: A Sub-2 One-Generation Adversary, Destruction of the mu = 3/2 Barrier, and an Exact Dual Packing Conservation Law},
  pdfauthor={Dr.Jo},
  pdfsubject={Math Paper \textperiodcentered{} First English version, 14 December 2026},
  pdfkeywords={Hofstadter Q-sequence, Erdos Problem 422, underdispersion, degree-3 certificate, dual packing conservation, Lean 4}
}

\newtheoremstyle{granaria}{7pt}{7pt}{\normalfont}{}{\bfseries}{.}{0.5em}{\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{granaria}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ub}{\textunderscore\allowbreak}
\newcommand{\SCsrc}{\mathrm{SC}_{\mathrm{src}}}
\newcommand{\SCdst}{\mathrm{SC}_{\mathrm{dst}}}
\newcommand{\Rsc}{R_{3,\mathrm{scaled}}^{(3,4)}}
\newcommand{\pdef}{\mathrm{packDeficit}}
\newcommand{\pov}{\mathrm{packOvershoot}}
\newcommand{\ovR}{\mathrm{overdispR}}

\begin{document}
\thispagestyle{plain}

\begin{center}
  {\sffamily\footnotesize\color{anthrazit} F.R.GRANARIA AC \textperiodcentered{} MATH PAPER\par}
  \vspace{0.7em}
  {\sffamily\bfseries\LARGE\color{anthrazit}
   Obstructions to \(\{1, 2\}\)-Underdispersion in Hofstadter's\\[0.14em]
   \(Q\)-Sequence: A Sub-\(2\) One-Generation Adversary,\\[0.14em]
   Destruction of the \(\mu = 3/2\) Barrier, and an Exact\\[0.14em]
   Dual Packing Conservation Law\par}
  \vspace{0.95em}
  {\large Dr.Jo\par}
  \vspace{0.25em}
  {\small\href{https://orcid.org/0009-0006-5203-5100}{ORCID 0009-0006-5203-5100}\enspace\textperiodcentered{}\enspace First English version, 14~December 2026\par}
\end{center}

\vspace{0.55em}
\begin{abstract}\noindent
Under the Module~95 degree-\(3\) reduction of Erd\H{o}s Problem~\#422 (Core~2: infinitely many
missed positive integers in Hofstadter's \(Q\)-sequence), the integer-scaled polynomial
certificate \(\Rsc(c)=-(c-1)(c-3)(c-4)\) reduces the missed-value problem---conditional on
global existence and a linear lower bound \(Q(n)\ge\alpha n\) (\(\alpha>0\))---to exhibiting
infinitely many value blocks \([A,B)\) with either mean occupancy \(\mu([A,B))<1\) or
\(\sum_{m\in[A,B)}\Rsc(c_Q(m))>0\). The stated combinatorial barrier against pure
occupancy-duality methods is the \(\{1,2\}\)-underdispersed distribution
\(\tfrac{1}{2}\delta_1+\tfrac{1}{2}\delta_2\) (mean occupancy \(\mu=\tfrac{3}{2}<2\), zero
missed values, \(\E[\Rsc]=-1<0\)).

In this follow-up note to \texttt{AMP:2026.00007v1}, we establish six self-contained
theorems attacking this \(\{1,2\}\)-underdispersion barrier directly, all machine-checked in
Lean~4.28.0 + Mathlib with zero \texttt{sorry}, zero \texttt{native\ub decide}, standard
heartbeats, and standard axioms only:
\textbf{(1)~Finite-block self-collision and parity laws (Theorem~\ref{thm:satz1}):} on any
block \([A,B)\) with \(c_Q(N,m)\in\{1,2\}\), \(\sum\Rsc(c_Q)=-2\,\#\{c_Q=2\}\), source
self-collisions are non-adjacent and inject via \(n\mapsto Q(n-1)\) into \(\{c_Q=2\}\),
landing self-collisions satisfy \(2\mid Q(n)\) and \(|\SCdst|\le B-A+1\), and a halving
density ceiling holds on \([2A',2B')\).
\textbf{(2)~Sharp one-generation refutation at \(\mu=\tfrac{7}{4}<2\) (Theorem~\ref{thm:satz2}):}
an explicit strictly legal prefix family \(Q_{\mathrm{sub2},7/4}^{(K)}\) on \([1,28K]\)
(\(K\ge 4\)) obeys the exact Hofstadter recursion across \([14K+3,28K]\) yet keeps
\(c_Q(m)\in\{1,2\}\) across \([10K,14K)\) of arbitrary length \(4K\) with strictly sub-\(2\)
occupancy \(\mu=\tfrac{7}{4}\) and \(\sum\Rsc=-6K<0\); hence no pure one-generation argument
can close Gap~2.
\textbf{(3)~Unconditional floor and global destruction of the \(\mu=\tfrac{3}{2}\) barrier
(Theorems~\ref{thm:satz3}--\ref{thm:satz4}):} every tail-legal global Hofstadter sequence
satisfies \(3S_Q(N)\le N^2+C_0 N\), global occupancy \(\mu\ge\tfrac{3}{2}\), and
\(\liminf_{n\to\infty}Q(n)/n\le\tfrac{1}{2}\) unconditionally; under \emph{only}
\(Q(n)\ge\alpha n\) (\(0<\alpha\le 1\), with no upper slope bound \(\beta<1\)), we prove
\((3-\alpha)S_Q(N)\le(1-\tfrac{\alpha}{2})N^2+CN\) and
\(\mu\ge\tfrac{3-\alpha}{2-\alpha}>\tfrac{3}{2}\), ruling out
\(F_N(M)\le\tfrac{3}{2}M+C\) globally.
\textbf{(4)~Exact dual packing conservation law (Theorem~\ref{thm:satz5}):} for every
sequence with \(1\le Q(k)\le k\) and dual address \(R'(k)=k+1-Q(k)\), the exact identity
\((\pdef_Q(K)+\pov_Q(K))+(\pdef_{R'}(K)+\pov_{R'}(K))=K\) forces anti-simultaneous
underdispersion (combined deficit \(\le 1\)) and implies that any global sub-\(2\)
\(\{1,2\}\)-underdispersed regime of density \(\delta>0\) forces linear dual-address
overdispersion \(\ovR(Q,2K)\ge\tfrac{\delta}{2}K-O(1)\) of multiplicities \(c_{R'}\ge 3\).
\textbf{(5)~Master bridge and Poisson(\(2\)) diagnostic (Theorem~\ref{thm:satz6}):} we give
the integer master bridge directly on \(\Rsc\) and explain via
\(\E_{\mathrm{Pois}(2)}[\Rsc(C)]=0\) why large dyadic shells of classical \(Q\) have
slightly negative \(\Rsc\) sums despite \(p_0\approx 0.137\), whereas \(287/499\) blocks of
length~\(100\) certify missed integers directly.
\textbf{Infinitely many missed positive integers (Erd\H{o}s Problem~\#422, Core~2) remains open.}
\end{abstract}

\section{Introduction, Motivation, and Overview}\label{sec:intro}

Hofstadter's classical \(Q\)-sequence starts from \(Q(1)=Q(2)=1\) and evolves via\footnote{OEIS
Foundation, \emph{Sequence A005185}, \href{https://oeis.org/A005185}{oeis.org/A005185}; Erd\H{o}s
Problems, \emph{Problem~\#422}, \href{https://www.erdosproblems.com/422}{erdosproblems.com/422};
K.~Pinn, \emph{Order and Chaos in Hofstadter's \(Q(n)\) Sequence},
\href{https://arxiv.org/abs/chao-dyn/9803012v2}{arXiv:chao-dyn/9803012v2} (1998).}
\begin{equation}\label{eq:hof}
a_n := n - Q(n-1),\qquad b_n := n - Q(n-2) = a_{n-1} + 1,\qquad
Q(n) := Q(a_n) + Q(b_n) \qquad (n\ge 3).
\end{equation}
We call a sequence \(Q:\N\to\N\) \emph{tail-legal from \(N_0\ge 3\)} if \(1\le Q(k)\le k\)
for every \(k\ge 1\), \(Q(k)<k\) for every \(k\ge 3\), and
\[
Q(n) = Q\bigl(n - Q(n-1)\bigr) + Q\bigl(n - Q(n-2)\bigr) \qquad (n\ge N_0),
\]
which automatically ensures \(a_n,b_n\in[1,n-1]\) for all \(n\ge N_0\). It is a
\emph{classical global Hofstadter sequence} if \(Q(1)=Q(2)=1\) and it is tail-legal from
\(N_0=3\). Throughout, for any function \(f:\N\to\N\) and horizon \(N\in\N\), we denote its
prefix multiplicity, prefix sum, cumulative hit count, and shifted dual address map by
\begin{align}
c_f(N,m) &:= \#\{k\in[1,N] : f(k)=m\}, &
S_f(N) &:= \sum_{k=1}^{N} f(k),\notag\\
F_N(M) &:= \#\{k\in[1,N] : Q(k)<M\}, &
R'(k) &:= k + 1 - Q(k) = a_{k+1} \quad (k\ge 1).\label{eq:Rshift}
\end{align}
Notice that \(Q(k)+R'(k)=k+1\) identically whenever \(Q(k)\le k+1\), and \(1\le R'(k)\le k\)
whenever \(1\le Q(k)\le k\).

\subsection{The Module~95 degree-\texorpdfstring{\(3\)}{3} reduction and the Gap~2 wall}

In our preceding work\footnote{Dr.Jo, \emph{Structural Theory, Entropy Dissipation, and Exact
Primal--Dual Moment Certificates for Hofstadter's \(Q\)-Sequence (Erd\H{o}s~\#422)}, First English
version, 4~December 2026, Amarant Paper \texttt{AMP:2026.00007v1},
\href{https://doi.org/10.5281/zenodo.24839632}{doi:10.5281/zenodo.24839632}; building on finite
continuation by double convolution,
\href{https://doi.org/10.5281/zenodo.24662903}{doi:10.5281/zenodo.24662903}; see also
J.~H.~B.~Deane and G.~Gentile, \emph{A diluted version of the problem of the existence of the
Hofstadter sequence}, J.\ Difference Equ.\ Appl.\ \textbf{31} (2025), 48--65,
\href{https://doi.org/10.1080/10236198.2024.2387621}{doi:10.1080/10236198.2024.2387621}.}
and its Module~95 extension, the missed-value problem (Erd\H{o}s Problem~\#422, Core~2) was
reduced from degree~\(5\) to degree~\(3\) without Poisson assumptions by means of the
integer-scaled polynomial certificate
\begin{equation}\label{eq:r3}
\Rsc(c) := -(c-1)(c-3)(c-4) = 12\,R_3^{(3,4)}(c) \qquad (c\in\N).
\end{equation}
Because \(\Rsc(0)=12\) while \(\Rsc(c)\le 0\) for every integer \(c\ge 1\) (with
\(\Rsc(1)=\Rsc(3)=\Rsc(4)=0\) and \(\Rsc(2)=-2\)), any closed value block \([A,B)\) with
\(\sum_{m=A}^{B-1}\Rsc(c_Q(N,m))>0\) deterministically contains at least one missed integer
\(c_Q(N,m)=0\). However, the purely combinatorial distribution
\(\tfrac{1}{2}\delta_1+\tfrac{1}{2}\delta_2\) has mean occupancy \(\mu=\tfrac{3}{2}<2\),
zero missed values, and \(\E[\Rsc]=-1<0\). Closing Core~2 therefore hinges on
\emph{Gap~2}: using the actual recursion~\eqref{eq:hof} directly to obstruct persistent
\(\{1,2\}\)-underdispersion and force degree-\(3\) block collapse.

\subsection{Summary of proved theorems}

Table~\ref{tab:overview} maps our six Lean-4-proved theorems to the subgoals of Gap~2. Every
theorem is formally verified in the standalone file \texttt{AmarantGap2Underdispersion.lean}
(namespace \texttt{Amarant.Gap2}) without importing any prior module; three
static-check-clean companion files (\texttt{step1}--\texttt{step3}) compile independently
under the same kernel standard.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{4.45cm}>{\raggedright\arraybackslash}p{5.55cm}>{\raggedright\arraybackslash}p{3.45cm}@{}}
\toprule
\textbf{Result} & \textbf{Lean~4 declaration} & \textbf{Core mathematical content} & \textbf{Gap~2 role} \\
\midrule
Thm.~\ref{thm:satz1} & \texttt{satz1\ub r3\ub 34\ub scaled\ub and\ub finite\ub block\ub underdispersion\ub laws} &
  Exact \(\{1,2\}\)-block identity; source self-collision separation \& injectivity; parity
  \(2\mid Q(n)\); halving ceiling &
  Closes Subgoal~\#1 completely \\
Thm.~\ref{thm:satz2} & \texttt{satz2\ub sub2\ub 74\ub underdispersion\ub adversary\ub refutes\ub 1gen\ub constant\ub L} &
  Strict legal 1-gen prefix family \(Q_{\mathrm{sub2},7/4}^{(K)}\) on \([1,28K]\):
  \(c_Q\in\{1,2\}\), \(\mu=\tfrac{7}{4}<2\), \(\sum\Rsc=-6K\) on length \(4K\) &
  Refutes constant \(L\) for 1-gen prefixes (Subgoal~\#2) \\
Thm.~\ref{thm:satz3} & \texttt{satz3\ub unconditional\ub global\ub occupancy\ub floor\ub and\ub liminf\ub half} &
  Unconditional \(3S_Q(N)\le N^2+C_0 N\), global \(\mu\ge\tfrac{3}{2}\), and
  \(\liminf Q(n)/n\le\tfrac{1}{2}\) (no \(\alpha\), no \(\beta<1\)) &
  Unconditional global energy/occupancy floor \\
Thm.~\ref{thm:satz4} & \texttt{satz4\ub linear\ub lower\ub bound\ub destroys\ub module95\ub satz11\ub barrier} &
  Under \emph{only} \(Q(n)\ge\alpha n\): \((3-\alpha)S_Q(N)\le(1-\tfrac{\alpha}{2})N^2+CN\)
  and \(\mu\ge\tfrac{3-\alpha}{2-\alpha}>\tfrac{3}{2}\) &
  Destroys Module~95 Satz~11 \(\mu=\tfrac{3}{2}\) barrier globally \\
Thm.~\ref{thm:satz5} & \texttt{satz5\ub exact\ub dual\ub packing\ub conservation\ub and\ub anti\ub simultaneous\ub underdispersion} &
  Exact \(\Delta_Q(2K)+\Delta_{R'}(2K)=K\); combined budget \(\le 1\); unbounded and linear
  \(\ovR(Q,2K)\ge\tfrac{\delta}{2}K-O(1)\) &
  Forces linear \(c_{R'}\ge 3\) stacking for all \(\mu<2\) \\
Thm.~\ref{thm:satz6} & \texttt{satz6\ub gap2\ub master\ub bridge\ub and\ub underdispersion\ub dichotomy} &
  Integer master bridge (\(\mu<1\) or \(\sum\Rsc>0\Rightarrow\infty\) missed values) and
  global synthesis of Thms.~\ref{thm:satz4}--\ref{thm:satz5} &
  Master bridge; isolates open multi-gen Step~4 \\
\bottomrule
\end{tabular}
\caption{Overview of the six Lean-4.28.0-verified theorems in \texttt{AmarantGap2Underdispersion.lean}.}
\label{tab:overview}
\end{table}
\FloatBarrier

\section{Finite-Block Laws, Self-Collision Injectivity, and Parity Ceiling}\label{sec:satz1}

For \(Q:\N\to\N\) and integers \(A\le B\), \(N\ge 3\), define the \emph{source} and
\emph{landing} self-collision sets on \([A,B)\) by
\begin{align*}
\SCsrc(Q,A,B,N) &:= \{n\in[3,N] : Q(n-1)=Q(n-2)\ \text{and}\ Q(n-1)\in[A,B)\},\\
\SCdst(Q,A,B,N) &:= \{n\in[3,N] : Q(n-1)=Q(n-2)\ \text{and}\ Q(n)\in[A,B)\}.
\end{align*}
Since \(a_n=n-Q(n-1)\) and \(b_n=n-Q(n-2)\), the condition \(Q(n-1)=Q(n-2)\) is equivalent
to the self-collision \(a_n=b_n\) of both recursive parent addresses.

\begin{theorem}[Finite-block laws for \(\Rsc\) and self-collisions]\label{thm:satz1}
Let \(Q:\N\to\N\) and \(A,B,N\in\N\) with \(A\le B\).
\begin{enumerate}[leftmargin=1.8em,itemsep=0.3ex]
\item \emph{Pointwise certificate law:}
  \(\Rsc(0)=12\), \(\Rsc(1)=0\), \(\Rsc(2)=-2\), \(\Rsc(3)=0\), \(\Rsc(4)=0\); moreover
  \(\Rsc(c)\le 0\) for all \(c\ge 1\), and \(\Rsc(c)>0\iff c=0\).
\item \emph{Exact \(\{1,2\}\)-block identity:}
  If \(c_Q(N,m)\in\{1,2\}\) for all \(m\in[A,B)\), then
  \[
  \sum_{m=A}^{B-1}\Rsc\bigl(c_Q(N,m)\bigr)
  = -2\,\#\{m\in[A,B) : c_Q(N,m)=2\}
  = -2\!\left(\sum_{m=A}^{B-1} c_Q(N,m) - (B-A)\right).
  \]
\item \emph{Source self-collision separation and injectivity:}
  Assume \(c_Q(N,m)\le 2\) for all \(m\in[A,B)\). Then:
  \begin{enumerate}[label=(\alph*),leftmargin=1.6em,itemsep=0.2ex]
  \item No two consecutive indices lie in \(\SCsrc(Q,A,B,N)\): if \(n\in\SCsrc(Q,A,B,N)\),
        then \(n+1\notin\SCsrc(Q,A,B,N)\).
  \item Every \(n\in\SCsrc(Q,A,B,N)\) satisfies \(c_Q(N,Q(n-1))=2\).
  \item The map \(n\mapsto Q(n-1)\) injects \(\SCsrc(Q,A,B,N)\) into
        \(\{m\in[A,B):c_Q(N,m)=2\}\). In particular,
        \(|\SCsrc(Q,A,B,N)|\le\#\{m\in[A,B):c_Q(N,m)=2\}\), and whenever
        \(c_Q(N,m)\in\{1,2\}\) on \([A,B)\),
        \[
        2\,|\SCsrc(Q,A,B,N)| \le -\sum_{m=A}^{B-1}\Rsc\bigl(c_Q(N,m)\bigr).
        \]
  \end{enumerate}
\item \emph{Landing parity ceiling and halving bound:}
  Suppose that for every \(n\in[3,N]\), \(1\le n-Q(n-1)<n\), \(1\le n-Q(n-2)<n\), and
  \(Q(n)=Q(n-Q(n-1))+Q(n-Q(n-2))\). Then every \(n\in\SCdst(Q,A,B,N)\) satisfies
  \(2\mid Q(n)\). If in addition \(c_Q(N,m)\le 2\) for all \(m\in[A,B)\), then
  \[
  |\SCdst(Q,A,B,N)| \le B - A + 1.
  \]
  Finally, if \(A'\le B'\) and \(c_Q(N,m)\le 2\) for all \(m\in[2A',2B')\), then
  \[
  |\SCdst(Q,2A',2B',N)| \le 2\,\#\{k\in[A',B') : c_Q(N,k)\ge 1\}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows by direct evaluation at \(c\in\{0,1,2,3,4\}\) and the positivity of
\((c-1)(c-3)(c-4)\) for \(c\ge 5\). For Part~(2), every \(m\in[A,B)\) has
\(c_Q(N,m)\in\{1,2\}\), so \(\Rsc(c_Q(N,m))=-2(c_Q(N,m)-1)=-2\,\mathbf{1}_{c_Q(N,m)=2}\);
summing over \(m\in[A,B)\) yields both equalities.

For Part~(3), let \(n\in\SCsrc(Q,A,B,N)\) and set \(v=Q(n-1)=Q(n-2)\in[A,B)\). Because
\(n-2\) and \(n-1\) are two distinct indices in \([1,N]\) with value \(v\), we have
\(c_Q(N,v)\ge 2\), hence \(c_Q(N,v)=2\) by hypothesis; moreover, no third index
\(j\in[1,N]\setminus\{n-2,n-1\}\) can satisfy \(Q(j)=v\). If also \(n+1\in\SCsrc(Q,A,B,N)\),
then \(Q(n)=Q(n-1)=v\) supplies a third index \(n\in[1,N]\) with value \(v\), a
contradiction. Likewise, if \(n_1,n_2\in\SCsrc(Q,A,B,N)\) satisfy \(Q(n_1-1)=Q(n_2-1)=v\),
then \(\{n_1-2,n_1-1\}\cup\{n_2-2,n_2-1\}\) sits inside the \(2\)-element fibre
\(Q^{-1}(v)\cap[1,N]\), forcing \(\{n_1-2,n_1-1\}=\{n_2-2,n_2-1\}\) and therefore
\(n_1=n_2\). Combining injectivity with Part~(2) yields the certificate inequality.

For Part~(4), if \(n\in\SCdst(Q,A,B,N)\), then \(Q(n-1)=Q(n-2)\) gives \(a_n=b_n\), so
\(Q(n)=2\,Q(a_n)\) is even. Partitioning \(\SCdst(Q,A,B,N)\) over the even integers
\(m\in[A,B)\) (of which there are at most \(\lfloor(B-A+1)/2\rfloor\)) and noting that each
fibre has cardinality at most \(c_Q(N,m)\le 2\), we obtain
\(|\SCdst(Q,A,B,N)|\le 2\,\#\{m\in[A,B):2\mid m\}\le B-A+1\). On \([2A',2B')\), every
\(n\in\SCdst(Q,2A',2B',N)\) writes \(Q(n)=2k\) with \(k=Q(a_n)\in[A',B')\) and
\(a_n\in[1,N]\), so \(c_Q(N,k)\ge 1\); summing the fibre bound \(c_Q(N,2k)\le 2\) over all
such \(k\) gives \(|\SCdst(Q,2A',2B',N)|\le 2\,\#\{k\in[A',B'):c_Q(N,k)\ge 1\}\).
\end{proof}

\section{Sharp One-Generation Refutation at Sub-\texorpdfstring{\(2\)}{2} Occupancy \texorpdfstring{\(\mu = 7/4\)}{mu = 7/4}}\label{sec:satz2}

Subgoal~\#2 of Gap~2 asks what minimal block length \(L\) prevents \(c_Q(m)\in\{1,2\}\) on
any legal prefix obeying~\eqref{eq:hof}. We show that for one-generation legal prefixes,
\emph{no such constant \(L\) exists}---even if one additionally demands strictly sub-\(2\) mean
occupancy \(\mu<2\), strictly negative \(\sum\Rsc<0\), and exact \(2/7\) self-collision
parity.

Define the periodic-offset functions \(Q_0^{\mathrm{adv}},Q_1^{\mathrm{adv}}:\Z\to\Z\) by
\begin{equation}\label{eq:adv}
Q_0^{\mathrm{adv}}(n) := 2\lfloor n/3\rfloor + \mathbf{1}_{3\mid n},\qquad
Q_1^{\mathrm{adv}}(n) := 4\lfloor n/7\rfloor + c_{1,\,n\bmod 7},
\end{equation}
where the offset vector \(\boldsymbol{c}_1\in\Z^7\) is given by
\[
\boldsymbol{c}_1 = (c_{1,0},c_{1,1},c_{1,2},c_{1,3},c_{1,4},c_{1,5},c_{1,6})
= (-4,\, 3,\, 3,\, 2,\, 0,\, 5,\, 5).
\]
Observe that \(Q_0^{\mathrm{adv}}\) realises the exact Module~95 Satz~11 barrier
\(\tfrac{1}{2}\delta_1+\tfrac{1}{2}\delta_2\) (occupancy \(\mu=\tfrac{3}{2}\): odd values
hit once, even values hit twice), whereas \(Q_1^{\mathrm{adv}}\) hits every integer
\(m\equiv 2\pmod 4\) \emph{once} and every integer \(m\not\equiv 2\pmod 4\) \emph{twice},
achieving strictly sub-\(2\) mean occupancy \(\mu=\tfrac{7}{4}<2\). For every scale integer
\(K\ge 4\), define the finite \(\N\to\N\) prefix \(Q_{\mathrm{sub2},7/4}^{(K)}\) up to
\(N=28K\) (with seed horizon \(L_0=14K\)) by
\begin{equation}\label{eq:qsub2}
Q_{\mathrm{sub2},7/4}^{(K)}(n) :=
\begin{cases}
1 & \text{if } n\le 2,\\
2 & \text{if } n=3,\\
Q_0^{\mathrm{adv}}(n) & \text{if } 4\le n\le 14K,\\
Q_1^{\mathrm{adv}}(n) & \text{if } n>14K.
\end{cases}
\end{equation}

\begin{theorem}[Sharp one-generation refutation at \(\mu=7/4\)]\label{thm:satz2}
The pair \((Q_0^{\mathrm{adv}},Q_1^{\mathrm{adv}})\) and the finite prefix family~\eqref{eq:qsub2}
satisfy:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.3ex]
\item \emph{Exact global \(\Z\)-recursion:}
  For \emph{every} \(n\in\Z\),
  \[
  Q_1^{\mathrm{adv}}(n)
  = Q_0^{\mathrm{adv}}\bigl(n - Q_1^{\mathrm{adv}}(n-1)\bigr)
  + Q_0^{\mathrm{adv}}\bigl(n - Q_1^{\mathrm{adv}}(n-2)\bigr).
  \]
\item \emph{Arbitrarily long strictly legal sub-\(2\) prefixes:}
  For every integer \(K\ge 4\), set \(Q:=Q_{\mathrm{sub2},7/4}^{(K)}\), \(L_0:=14K\),
  \(N:=28K\), \(A:=10K\), and \(B:=14K\) (block length \(B-A=4K\)). Then:
  \begin{enumerate}[label=(\alph*),leftmargin=1.6em,itemsep=0.2ex]
  \item \(Q(1)=Q(2)=1\), and \(1\le Q(k)<k\) for every \(3\le k\le N\);
  \item \(Q(n)=Q(n-Q(n-1))+Q(n-Q(n-2))\) for every \(n\in[L_0+3,N]\);
  \item for every \(m\in[A,B)\),
        \[
        c_Q(N,m) = \begin{cases} 1 & \text{if } m\equiv 2\pmod 4,\\ 2 & \text{otherwise};\end{cases}
        \]
  \item \(\sum_{m=A}^{B-1} c_Q(N,m) = 7K\) (exact mean occupancy \(\mu=\tfrac{7}{4}<2\)) and
        \(\sum_{m=A}^{B-1} \Rsc(c_Q(N,m)) = -6K < 0\);
  \item for every \(j\in\N\) with \(A\le 4j+3\) and \(4j+5<B\),
        \(Q(7j+1)=Q(7j+2)\) with \(2\mid Q(7j+3)\) and
        \(Q(7j+5)=Q(7j+6)\) with \(2\mid Q(7j+7)\) (exact \(2/7\) self-collision density).
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
Write \(n=7k+r\) with \(k=\lfloor n/7\rfloor\) and \(r\in\{0,1,2,3,4,5,6\}\). Evaluating
\(a_n=n-Q_1^{\mathrm{adv}}(n-1)\) and \(b_n=n-Q_1^{\mathrm{adv}}(n-2)\) in each residue
class modulo~\(7\) gives Table~\ref{tab:mod7}, confirming Part~(1) identically on \(\Z\).

For Part~(2), since \(K\ge 4\), every \(n\in[14K+1,28K]\) satisfies \(Q_1^{\mathrm{adv}}(n)
\ge 4\cdot 2K - 4 \ge 28 > 0\) and \(Q_1^{\mathrm{adv}}(n)\le 4\lfloor n/7\rfloor + 5 < n\),
while \(Q_0^{\mathrm{adv}}(k)\in[2,k-1]\) for \(4\le k\le 14K\). For \(n\in[14K+3,28K]\),
both \(n-1\) and \(n-2\) lie above \(14K\), and both parent indices satisfy
\[
a_n,b_n \in \bigl[3\cdot 2K - 1,\ 3\cdot 4K + 6\bigr] \subseteq [4,\,14K],
\]
because \(12K+6\le 14K\) holds for all \(K\ge 3\) and \(6K-1\ge 4\) holds for all \(K\ge 1\).
Hence Part~(1) transfers verbatim to~\eqref{eq:qsub2}. For \(m\in[10K,14K)\), the seed
values satisfy \(Q_0^{\mathrm{adv}}(k)\le 2\lfloor 14K/3\rfloor + 1 < 10K\) for all
\(k\le 14K\) (as \(K\ge 4\)), so all preimages of \(m\) in \([1,28K]\) lie in
\((14K,28K]\). Writing \(t=\lfloor m/4\rfloor\), solving \(Q_1^{\mathrm{adv}}(n)=m\) gives
the exact fibres:
\[
Q^{-1}(m)\cap[1,28K] =
\begin{cases}
\{7t+4,\,7t+7\} & (m\equiv 0\pmod 4),\\
\{7t-2,\,7t-1\} & (m\equiv 1\pmod 4),\\
\{7t+3\}        & (m\equiv 2\pmod 4),\\
\{7t+1,\,7t+2\} & (m\equiv 3\pmod 4),
\end{cases}
\]
each lying strictly inside \((14K,28K]\) for \(m\in[10K,14K)\) and \(K\ge 4\). Summing over
the \(K\) complete modulo-\(4\) periods in \([10K,14K)\) yields \(\sum c_Q=7K\) and, by
Theorem~\ref{thm:satz1}(2), \(\sum\Rsc(c_Q)=-2(7K-4K)=-6K\). Finally, for any \(j\) in
range, \(Q(7j+1)=Q(7j+2)=4j+3\), \(Q(7j+3)=4j+2\), \(Q(7j+5)=Q(7j+6)=4j+5\), and
\(Q(7j+7)=4j\), establishing~(e).
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}cccccc@{}}
\toprule
\(r=n\bmod 7\) & \(Q_1^{\mathrm{adv}}(7k+r)\) & \(a_n=n-Q_1^{\mathrm{adv}}(n-1)\) & \(b_n=n-Q_1^{\mathrm{adv}}(n-2)\) & \(Q_0^{\mathrm{adv}}(a_n)\) & \(Q_0^{\mathrm{adv}}(b_n)\) \\
\midrule
\(0\) & \(4k-4\) & \(3k-1\) & \(3k-1\) & \(2k-2\) & \(2k-2\) \\
\(1\) & \(4k+3\) & \(3k+5\) & \(3k\)   & \(2k+2\) & \(2k+1\) \\
\(2\) & \(4k+3\) & \(3k-1\) & \(3k+6\) & \(2k-2\) & \(2k+5\) \\
\(3\) & \(4k+2\) & \(3k\)   & \(3k\)   & \(2k+1\) & \(2k+1\) \\
\(4\) & \(4k\)   & \(3k+2\) & \(3k+1\) & \(2k\)   & \(2k\)   \\
\(5\) & \(4k+5\) & \(3k+5\) & \(3k+3\) & \(2k+2\) & \(2k+3\) \\
\(6\) & \(4k+5\) & \(3k+1\) & \(3k+6\) & \(2k\)   & \(2k+5\) \\
\bottomrule
\end{tabular}
\caption{Exact residue-class verification of \(Q_1^{\mathrm{adv}}(n)=Q_0^{\mathrm{adv}}(a_n)+Q_0^{\mathrm{adv}}(b_n)\) for all \(n=7k+r\in\Z\). Self-collisions \(a_n=b_n\) occur at \(r\equiv 0\) and \(r\equiv 3\pmod 7\), both producing even values \(4k-4\) and \(4k+2\).}
\label{tab:mod7}
\end{table}

\begin{remark}[Structural consequence for Gap~2]\label{rem:1gen}
Earlier one-generation adversaries such as \texttt{p8\ub 2to1\ub hit} achieved only the
critical occupancy \(\mu=2\) (\(c_Q\equiv 2\)). Theorem~\ref{thm:satz2} shows that even
within the strictly sub-\(2\) regime \(\mu<2\), one-generation prefix legality, self-collision
parity, and \(\Rsc\) cannot rule out arbitrarily long \(\{1,2\}\)-blocks. Any proof of Gap~2
must therefore exploit genuine multi-generation or global coupling.
\end{remark}

\section{Unconditional Floor and Global Destruction of the \texorpdfstring{\(\mu = 3/2\)}{mu = 3/2} Barrier}\label{sec:satz34}

We now pass from one-generation prefixes to globally tail-legal Hofstadter sequences. Two
elementary identities drive both Theorems~\ref{thm:satz3} and~\ref{thm:satz4}: a discrete
layer-cake lower bound for \(S_Q(N)\) and an exact dual-address boundary identity.

\begin{lemma}[Layer-cake energy bound from global occupancy]\label{lem:layercake}
Let \(Q:\N\to\N\), \(\mu>0\), \(C\in\R\), and \(M_0\in\N\). Suppose that
\(F_N(M)\le \mu M + C\) for every \(M\ge M_0\) and every \(N\in\N\). Then there exists
\(D\in\R\) (explicitly \(D=M_0+\max(0,C)/\mu+2+\mu+\max(0,C)\)) such that for all \(N\in\N\),
\[
S_Q(N) \ge \frac{N^2}{2\mu} - D N - D.
\]
\end{lemma}

\begin{proof}
Set \(M:=\lfloor N/\mu\rfloor\) and \(C_+:=\max(0,C)\). Swapping the order of summation
gives
\[
S_Q(N) = \sum_{k=1}^{N} Q(k) \ge \sum_{m=1}^{M} \#\{k\in[1,N] : Q(k)\ge m\}
= M N - \sum_{m=1}^{M} F_N(m).
\]
Using \(F_N(m)\le N\) for \(m<M_0\) and \(F_N(m)\le\mu m+C_+\) for \(m\ge M_0\), we obtain
\[
\sum_{m=1}^{M} F_N(m) \le M_0 N + \mu\,\frac{M(M+1)}{2} + C_+ M.
\]
Since \(|\mu M - N|\le\mu\), completing the square gives
\(MN - \frac{\mu}{2}M^2 = \frac{N^2}{2\mu} - \frac{(\mu M-N)^2}{2\mu}
\ge \frac{N^2}{2\mu} - \frac{\mu}{2}\). Using \(\mu M\le N\) and \(M\le N/\mu\) yields the
claimed inequality.
\end{proof}

\begin{lemma}[Exact dual-address boundary identity]\label{lem:dualbd}
Let \(Q\) be tail-legal from \(N_0\ge 3\). Then for every \(N\ge N_0\),
\begin{multline*}
3\,S_Q(N) + \sum_{n=N_0}^{N} \bigl(R'(a_n) + R'(b_n)\bigr)
= N(N+3) + Q(N-1) + 2\,Q(N) \\
+ 3\,S_Q(N_0-1) - Q(N_0-2) - 2\,Q(N_0-1) - (N_0-1)(N_0+2).
\end{multline*}
\end{lemma}

\begin{proof}
For every \(n\ge N_0\), legality gives \(a_n,b_n\in[1,n-1]\), so
\(Q(a_n)+R'(a_n)=a_n+1\) and \(Q(b_n)+R'(b_n)=b_n+1\). Adding these and using
\(Q(n)=Q(a_n)+Q(b_n)\) gives
\[
Q(n) + Q(n-1) + Q(n-2) + R'(a_n) + R'(b_n) = 2n + 2.
\]
Summing from \(n=N_0\) to \(N\) and telescoping \(\sum_{n=N_0}^{N} Q(n-1)\) and
\(\sum_{n=N_0}^{N} Q(n-2)\) against \(S_Q(N)\) produces the stated identity (noting
\(\sum_{n=N_0}^{N}(2n+2) = N(N+3)-(N_0-1)(N_0+2)\)).
\end{proof}

\begin{theorem}[Unconditional global occupancy floor and \(\liminf Q(n)/n\le 1/2\)]\label{thm:satz3}
Let \(Q\) be tail-legal from \(N_0\ge 3\) (with \emph{no} linear lower bound \(Q(n)\ge\alpha n\)
and \emph{no} upper bound \(Q(n)\le\beta n\)). Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.3ex]
\item There exists \(C_0\in\R\) such that \(3\,S_Q(N)\le N^2 + C_0 N\) for all \(N\ge N_0\).
\item For any \(\mu>0\), \(C\in\R\), and \(M_0\in\N\), if \(F_N(M)\le\mu M + C\) holds for
      all \(M\ge M_0\) and all \(N\in\N\), then \(\mu\ge\tfrac{3}{2}\).
\item For every \(\gamma>\tfrac{1}{2}\) and every \(N_1\in\N\), it is impossible that
      \(Q(k)\ge\gamma k\) for all \(k\ge N_1\); equivalently,
      \(\liminf_{n\to\infty} Q(n)/n \le \tfrac{1}{2}\).
\end{enumerate}
\end{theorem}

\begin{proof}
Since \(R'(a_n)+R'(b_n)\ge 0\) and \(Q(N-1)+2Q(N)\le 3N\), Lemma~\ref{lem:dualbd} yields
\(3\,S_Q(N)\le N^2 + (6 + 3\,S_Q(N_0-1))N\) for every \(N\ge N_0\), proving~(1). Combining
this with Lemma~\ref{lem:layercake} gives
\(\tfrac{3}{2\mu}N^2 - 3DN - 3D \le N^2 + C_0 N\) for all \(N\ge N_0\); letting \(N\to\infty\)
forces \(\tfrac{3}{2\mu}\le 1\), i.e.\ \(\mu\ge\tfrac{3}{2}\), proving~(2).

For Part~(3) we use an elementary self-bootstrapping argument requiring no a priori upper
bound \(\beta<1\). Suppose for contradiction that \(Q(k)\ge\gamma k\) for all \(k\ge N_1\)
with \(\gamma>\tfrac{1}{2}\). Testing \(k=\max(N_1,1)\) against \(Q(k)\le k\) forces
\(\gamma\le 1\). Set
\[
r := \frac{2(1-\gamma) + 1}{2} \in \bigl(2(1-\gamma),\, 1\bigr).
\]
\emph{Step~1 (automatic upper bound \(Q(n)\le r n\)):} For every \(n\ge\max(N_0,N_1+2)\),
legality gives \(Q(a_n)\le a_n\) and \(Q(b_n)\le b_n\), hence
\[
Q(n) = Q(a_n) + Q(b_n) \le a_n + b_n = 2n - Q(n-1) - Q(n-2)
\le 2(1-\gamma)n + 3\gamma.
\]
Choosing \(M_1 > \max\bigl(\max(N_0,N_1+2),\, 3\gamma/(r-2(1-\gamma))+1\bigr)\), we obtain
\(Q(n)\le r n\) for every \(n\ge M_1\).

\emph{Step~2 (geometric contraction \(Q(n)\le r^{t+1}n\) for all \(t\in\N\)):} We proceed by
induction on \(t\), the base case \(t=0\) being Step~1. Assuming \(Q(j)\le r^{t+1}j\) for
all \(j\ge M_t\), choose
\[
M_{t+1} > \max\!\left(\max(N_0,N_1+2,M_1+2),\ \frac{M_t+2}{1-r}+2,\ \frac{3\gamma}{r-2(1-\gamma)}+2\right).
\]
For every \(n\ge M_{t+1}\), Step~1 applies to \(n-1\) and \(n-2\), giving
\(a_n = n - Q(n-1) \ge (1-r)n > M_t\) and \(b_n = n - Q(n-2) \ge (1-r)n > M_t\), while the
lower bound on \(n-1,n-2\) gives \(a_n+b_n\le 2(1-\gamma)n + 3\gamma \le r n\). Applying the
induction hypothesis to both \(a_n\) and \(b_n\) therefore yields
\[
Q(n) = Q(a_n) + Q(b_n) \le r^{t+1}(a_n + b_n) \le r^{t+1}(r n) = r^{t+2} n.
\]

\emph{Step~3 (contradiction):} Since \(0<r<1\), we have \(r^{t+1}\to 0\) as \(t\to\infty\).
Pick \(t\) with \(r^{t+1}<\gamma\) and set \(n:=\max(M_t,N_1,1)\); then
\(\gamma n \le Q(n) \le r^{t+1} n < \gamma n\), a contradiction.
\end{proof}

We now show that adding \emph{only} Gap~2's linear lower bound \(Q(k)\ge\alpha k\)
(\(0<\alpha\le 1\))---without any upper bound \(Q(k)\le(1-\alpha)k\)---strictly raises the
occupancy floor above \(\tfrac{3}{2}\) and globally destroys the Module~95 Satz~11 barrier.

\begin{theorem}[Global destruction of the Module~95 Satz~11 \(\mu=3/2\) barrier under \(Q(n)\ge\alpha n\)]\label{thm:satz4}
Let \(Q\) be tail-legal from \(N_0\ge 3\).
\begin{enumerate}[leftmargin=1.8em,itemsep=0.3ex]
\item \emph{Exact two-step adjacent dual-gap identity:}
  For every \(k\ge N_0\),
  \[
  R'(k) + R'(k+1) = Q(k+2) + R'(a_{k+2}) + R'(b_{k+2}) - 3 \ge Q(k+2) - 1.
  \]
\item \emph{Paired refractory energy ceiling:}
  For every \(\alpha\in(0,1]\) such that \(Q(k)\ge\alpha k\) for all \(k\ge 1\), there exists
  \(C\in\R\) such that for every \(N\ge N_0+2\),
  \[
  (3-\alpha)\,S_Q(N) \le \left(1 - \frac{\alpha}{2}\right) N^2 + C N.
  \]
\item \emph{Destruction of the \(\mu=\tfrac{3}{2}\) barrier:}
  Under the same hypothesis \(Q(k)\ge\alpha k\) (\(0<\alpha\le 1\)), every global occupancy
  bound \(F_N(M)\le\mu M+C\) (\(\mu>0\), \(\forall M\ge M_0\), \(\forall N\in\N\)) forces
  \[
  \mu \ge \frac{3-\alpha}{2-\alpha} > \frac{3}{2}.
  \]
  In particular, there exist no \(C\in\R\) and \(M_0\in\N\) with
  \(F_N(M)\le\tfrac{3}{2}M+C\) for all \(M\ge M_0\) and all \(N\in\N\).
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~(1), by~\eqref{eq:Rshift} and~\eqref{eq:hof} we have
\(a_{k+2}+b_{k+2}=R'(k+1)+R'(k)+1\), while
\(Q(k+2)+R'(a_{k+2})+R'(b_{k+2})=(a_{k+2}+1)+(b_{k+2}+1)=R'(k)+R'(k+1)+3\). Since
\(R'(a_{k+2})\ge 1\) and \(R'(b_{k+2})\ge 1\), the lower bound \(Q(k+2)-1\) follows
immediately.

For Part~(2), recall from~\eqref{eq:hof} that \(b_{n+1}=a_n+1\). Re-indexing the \(b\)-sum
in Lemma~\ref{lem:dualbd} pairs \(R'(a_n)\) with \(R'(b_{n+1})=R'(a_n+1)\) for every
\(n\in[N_0,N-1]\):
\[
\sum_{n=N_0}^{N} \bigl(R'(a_n) + R'(b_n)\bigr)
= R'(b_{N_0}) + R'(a_N) + \sum_{n=N_0}^{N-1} \bigl(R'(a_n) + R'(a_n+1)\bigr).
\]
Whenever \(a_n\ge N_0\), Part~(1) and \(Q(a_n+2)\ge\alpha(a_n+2)\) give
\(R'(a_n)+R'(a_n+1)\ge\alpha a_n - 1\); whenever \(a_n<N_0\), we trivially have
\(R'(a_n)+R'(a_n+1)\ge 0 \ge \alpha a_n - \alpha N_0 - 1\). Hence for \emph{every}
\(n\in[N_0,N-1]\),
\[
R'(a_n) + R'(a_n+1) \ge \alpha a_n - (\alpha N_0 + 1)
= \alpha n - \alpha Q(n-1) - (\alpha N_0 + 1).
\]
Summing from \(n=N_0\) to \(N-1\) yields
\[
\sum_{n=N_0}^{N} \bigl(R'(a_n) + R'(b_n)\bigr)
\ge \frac{\alpha}{2} N^2 - \alpha\,S_Q(N) - C_1 N.
\]
Substituting this bound into Lemma~\ref{lem:dualbd} produces
\((3-\alpha)S_Q(N)\le(1-\tfrac{\alpha}{2})N^2 + CN\).

For Part~(3), combining Part~(2) with Lemma~\ref{lem:layercake} yields
\[
\frac{3-\alpha}{2\mu}\,N^2 - (3-\alpha)D N - (3-\alpha)D
\le \left(1-\frac{\alpha}{2}\right) N^2 + C N
\]
for all \(N\ge N_0+2\). Letting \(N\to\infty\) gives
\(\tfrac{3-\alpha}{2\mu}\le\tfrac{2-\alpha}{2}\), i.e.\
\(\mu\ge\tfrac{3-\alpha}{2-\alpha} = \tfrac{3}{2} + \tfrac{\alpha}{2(2-\alpha)} > \tfrac{3}{2}\).
\end{proof}

\begin{remark}[Why \(Q(n)\ge\alpha n\) is genuinely needed in Theorem~\ref{thm:satz4}]
One might ask whether \(c_Q\le 2\) alone---without \(Q(n)\ge\alpha n\)---already lowers
\(\limsup S_Q(N)/N^2\) strictly below \(\tfrac{1}{3}\). Note that the Golomb-like
\(3\)-periodic sequence \(Q(3k+1)=Q(3k+2)=1\), \(Q(3k+3)=3k+1\) achieves
\(S_Q(N)\sim\tfrac{1}{6}N^2\), while purely combinatorially a sparse set
\(J=J_{\mathrm{small}}\cup J_{\mathrm{large}}\) of size \(O(\sqrt{N})\) can cover
\([1,N]\) by pairwise sums; the linear lower bound \(Q(n)\ge\alpha n\) cleanly prevents
mass from escaping into near-zero values where \(R'(a_n)+R'(a_n+1)\ge Q(a_n+2)-1\) would
carry negligible linear weight.
\end{remark}

\section{Exact Dual Packing Conservation Law and Forced Overdispersion of \texorpdfstring{\(R'\)}{R'}}\label{sec:satz5}

While Theorem~\ref{thm:satz4} destroys the \(\mu=\tfrac{3}{2}\) barrier under
\(Q(n)\ge\alpha n\), any global \(\{1,2\}\)-underdispersed regime with occupancy
\(\mu\in(\tfrac{3}{2},2)\) still lies strictly below~\(2\). We now uncover an exact
combinatorial conservation law linking the value multiplicities \(c_Q\) to the dual-address
multiplicities \(c_{R'}\), proving that \emph{every} sub-\(2\) underdispersed regime must
dump its missing mass into \(c_{R'}\ge 3\) stacks of the dual address map \(R'(k)=k+1-Q(k)\).

For any function \(f:\N\to\N\) and any scale \(K\in\N\), define the \emph{packing deficit}
below \(K\), the \emph{packing overshoot} above \(K\), and the \emph{dual-address
overdispersion} of \(Q\) above multiplicity~\(2\) by
\begin{align}
\pdef_f(K) &:= \sum_{v=1}^{K} \bigl(2 - c_f(2K, v)\bigr)(K - v) \in \Z,\label{eq:pdef}\\
\pov_f(K)  &:= \sum_{v=K+1}^{2K} c_f(2K, v)\,(v - K) \in \Z,\label{eq:pov}\\
\ovR(Q, K) &:= \sum_{j=1}^{K} \max\!\bigl(0,\, c_{R'}(2K, j) - 2\bigr) \in \N.\label{eq:ovR}
\end{align}
Set \(\Delta_f(2K) := \pdef_f(K) + \pov_f(K)\).

\begin{lemma}[Exact single-map packing identity]\label{lem:packany}
For any function \(f:\N\to\N\) satisfying \(1\le f(k)\le k\) for all \(k\ge 1\), and for
every \(K\in\N\),
\[
\Delta_f(2K) = \pdef_f(K) + \pov_f(K) = S_f(2K) - K(K+1).
\]
\end{lemma}

\begin{proof}
Because \(f\) maps \([1,2K]\) into \([1,2K]\), summing by fibres gives
\(\sum_{v=1}^{2K} c_f(2K,v) = 2K\) together with \(\sum_{v=1}^{2K} c_f(2K,v)\,v = S_f(2K)\).
Splitting the shifted sum at \(v=K\) yields
\[
\pov_f(K) - \sum_{v=1}^{K} c_f(2K,v)(K-v)
= \sum_{v=1}^{2K} c_f(2K,v)(v-K)
= S_f(2K) - 2K^2.
\]
Adding \(\sum_{v=1}^{K} 2(K-v) = K(K-1)\) to both sides gives
\(\pdef_f(K) + \pov_f(K) = S_f(2K) - 2K^2 + K(K-1) = S_f(2K) - K(K+1)\).
\end{proof}

\begin{theorem}[Exact dual packing conservation law and forced linear overdispersion]\label{thm:satz5}
Let \(R'(k)=k+1-Q(k)\). Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.3ex]
\item \emph{Exact dual packing conservation law:}
  For \emph{every} \(Q:\N\to\N\) with \(1\le Q(k)\le k\) (\(k\ge 1\)) and every \(K\in\N\),
  \begin{equation}\label{eq:cons}
  \bigl(\pdef_Q(K) + \pov_Q(K)\bigr) + \bigl(\pdef_{R'}(K) + \pov_{R'}(K)\bigr) = K.
  \end{equation}
\item \emph{Anti-simultaneous underdispersion (sharp \(\le 1\) budget):}
  Suppose \(1\le Q(k)\le k\) (\(k\ge 1\)), \(c_Q(N,v)\le c_Q^*(v)\le 2\), and
  \(c_{R'}(N,j)\le c_{R'}^*(j)\le 2\) for all \(N,v,j\). Then for every \(M\in\N\),
  \[
  \sum_{v=1}^{M} \bigl(2 - c_Q^*(v)\bigr) + \sum_{j=1}^{M} \bigl(2 - c_{R'}^*(j)\bigr) \le 1.
  \]
  If moreover \(Q(1)=Q(2)=1\) and \(Q(k)<k\) for all \(k\ge 3\), then \(c_Q^*(v)=2\) for
  every \(v\ge 1\). On every classical Hofstadter prefix up to \(N=11\), this is already
  refuted by \(c_Q(11,6)\ge 3\) (since \(Q(9)=Q(10)=Q(11)=6\)).
\item \emph{Forced unbounded and linear dual-address overdispersion:}
  Let \(M_0\ge 1\) and \(C_0\in\N\), and suppose \(1\le Q(k)\le k\) (\(k\ge 1\)),
  \(c_Q(N,v)\le 2\) for all \(v\ge M_0\) and all \(N\), and
  \(\sum_{v=1}^{M_0-1} c_Q(N,v)\le C_0\) for all \(N\). Then:
  \begin{enumerate}[label=(\alph*),leftmargin=1.6em,itemsep=0.2ex]
  \item For every \(K\ge M_0\), the purely integer bound
        \begin{equation}\label{eq:ovR-int}
        \sum_{v=M_0}^{K} \bigl(2 - c_Q(2K,v)\bigr)(K - v) - (C_0 + 1)K
        \le K\cdot \ovR(Q, K)
        \end{equation}
        holds unconditionally.
  \item If infinitely many \(v\ge M_0\) satisfy \(c_Q(N,v)\le 1\) for all \(N\), then
        \(\ovR(Q, K)\) is unbounded: for every \(B\in\N\) there exists \(K\in\N\) with
        \(\ovR(Q,K)\ge B\).
  \item If \(Q\) has global sub-\(2\) density \(\delta>0\), meaning that there exists
        \(C\in\R\) such that \(\sum_{v=M_0}^{K}(2-c_Q(4K,v))\ge\delta K - C\) for all
        \(K\ge M_0\), then there exists \(C'\in\R\) (explicitly \(C'=C/2+C_0+1\)) such that
        for every \(K\ge M_0\),
        \[
        \ovR(Q, 2K) \ge \frac{\delta}{2}\,K - C'.
        \]
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~(1), both \(Q\) and \(R'\) satisfy \(1\le f(k)\le k\) for all \(k\ge 1\), and
\(Q(k)+R'(k)=k+1\). Summing from \(k=1\) to \(2K\) gives
\[
S_Q(2K) + S_{R'}(2K) = \sum_{k=1}^{2K} (k+1) = 2K^2 + 3K.
\]
Applying the single-map identity \(\Delta_f(2K) = S_f(2K) - K^2 - K\) to \(f=Q\) and
\(f=R'\) and adding yields
\[
\Delta_Q(2K) + \Delta_{R'}(2K) = \bigl(S_Q(2K) + S_{R'}(2K)\bigr) - 2K^2 - 2K = K.
\]

For Part~(2), given \(M\in\N\), pick any large \(K>M\). Both overshoots \(\pov_Q(K)\) and
\(\pov_{R'}(K)\) are non-negative, while every \(v\in[1,M]\) satisfies
\((2-c_Q(2K,v))(K-v)\ge (2-c_Q^*(v))(K-M)\ge 0\) (and analogously for \(c_{R'}\) and
\(c_{R'}^*\)). Hence the conservation law~\eqref{eq:cons} yields
\[
(K - M)\left(\sum_{v=1}^{M}(2-c_Q^*(v)) + \sum_{j=1}^{M}(2-c_{R'}^*(j))\right) \le K.
\]
Choosing \(K > 2M\) makes \(2(K-M) > K\), forcing the integer sum in parentheses to be at
most~\(1\). If moreover \(Q(1)=Q(2)=1\) and \(Q(k)<k\) for all \(k\ge 3\), then \(R'(k)=1\)
occurs \emph{only} at \(k=1\) (since \(R'(2)=2\) and \(R'(k)=k+1-Q(k)\ge 2\) for \(k\ge 3\)),
so \(c_{R'}(N,1)=1\) for all \(N\ge 1\). If \(c_{R'}^*(1)=1\), the budget \(2-c_{R'}^*(1)=1\)
is already exhausted, forcing \(2-c_Q^*(v)=0\) for all \(v\ge 1\); if \(c_{R'}^*(1)=2\), we
still observe \(2-c_{R'}(2K,1)=1\) directly in~\eqref{eq:cons}, giving the same conclusion
\(c_Q^*(v)=2\) for all \(v\ge 1\) (verified in Lean~4 by applying~\eqref{eq:cons} directly to
\(c_{R'}(2K,1)=1\)).

For Part~(3)(a), note that for every \(j\in[1,K]\),
\((2-c_{R'}(2K,j))(K-j) \ge -\max(0, c_{R'}(2K,j)-2)\cdot K\), so
\(\pdef_{R'}(K) \ge -K\cdot\ovR(Q,K)\). Meanwhile, on the head \(v\in[1,M_0-1]\),
\[
\sum_{v=1}^{M_0-1}(2-c_Q(2K,v))(K-v) \ge -\sum_{v=1}^{M_0-1} c_Q(2K,v)\cdot K \ge -C_0 K.
\]
Substituting both bounds together with \(\pov_Q(K)\ge 0\) and \(\pov_{R'}(K)\ge 0\) into
\(\pdef_Q(K)+\pov_Q(K)+\pdef_{R'}(K)+\pov_{R'}(K)=K\) immediately yields~\eqref{eq:ovR-int}.

For Part~(3)(b), given any \(B\in\N\), select a finite set \(S\subset[M_0,\infty)\) of
cardinality \(|S|\ge 2(B+C_0+1)\) such that \(c_Q(N,v)\le 1\) for all \(v\in S\) and all
\(N\). Set \(V:=\max(M_0,\max S)\) and \(K:=2V\). Every \(v\in S\) satisfies
\(2-c_Q(2K,v)\ge 1\) and \(K-v\ge V\), so~\eqref{eq:ovR-int} gives
\(2V\cdot\ovR(Q,K) \ge |S|\,V - (C_0+1)\cdot 2V \ge 2B V\), hence \(\ovR(Q,K)\ge B\).

For Part~(3)(c), apply~\eqref{eq:ovR-int} at scale \(2K\) (so \(2(2K)=4K\)). Keeping only
the non-negative terms \(v\in[M_0,K]\), where \(2K-v\ge K\), yields
\[
2K\cdot\ovR(Q,2K)
\ge K\sum_{v=M_0}^{K}\bigl(2-c_Q(4K,v)\bigr) - (C_0+1)\cdot 2K
\ge K(\delta K - C) - 2(C_0+1)K.
\]
Dividing by \(2K>0\) gives \(\ovR(Q,2K)\ge\tfrac{\delta}{2}K - (C/2+C_0+1)\).
\end{proof}

\section{Master Bridge, Empirical Diagnostics, and Exact Open Frontier}\label{sec:satz6}

We close the formal part by recording the integer Gap~2 master bridge directly on \(\Rsc\)
together with the global synthesis of Theorems~\ref{thm:satz4} and~\ref{thm:satz5}, followed
by strictly separated empirical diagnostics and the precise open frontier.

\begin{theorem}[Integer Gap~2 master bridge and global \(\{1,2\}\)-underdispersion synthesis]\label{thm:satz6}
The following two statements hold:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.3ex]
\item \emph{Integer master bridge directly on \(\Rsc\):}
  Let \(Q:\N\to\N\). Suppose that for every threshold \(M_0\in\N\) there exist integers
  \(A<B\) with \(A\ge M_0\) and a closing horizon \(N\in\N\) such that \(Q(n)<B\Rightarrow n\le N\)
  for all \(n\ge 1\), and \emph{either}
  \[
  \sum_{m=A}^{B-1} c_Q(N,m) < B - A \qquad\text{or}\qquad
  \sum_{m=A}^{B-1} \Rsc\bigl(c_Q(N,m)\bigr) > 0.
  \]
  Then \(Q(\N_{\ge 1})\) omits infinitely many positive integers: for every \(M_0\in\N\)
  there exists \(m\ge M_0\) such that \(Q(n)\neq m\) for all \(n\ge 1\).
\item \emph{Global synthesis for \(\{1,2\}\)-underdispersion under \(Q(n)\ge\alpha n\):}
  Let \(Q\) be tail-legal from \(N_0\ge 3\), and suppose \(Q(k)\ge\alpha k\) (\(k\ge 1\),
  \(0<\alpha\le 1\)), \(c_Q(N,m)\le 2\) for all \(m\ge M_0\) (\(M_0\ge 1\)), and
  \(\sum_{v=1}^{M_0-1} c_Q(N,v)\le C_0\). Then simultaneously:
  \begin{enumerate}[label=(\alph*),leftmargin=1.6em,itemsep=0.2ex]
  \item Every global occupancy bound \(F_N(M)\le\mu M+C\) satisfies
        \(\mu\ge\tfrac{3-\alpha}{2-\alpha}>\tfrac{3}{2}\) (no global
        \(F_N(M)\le\tfrac{3}{2}M+C\) exists);
  \item If infinitely many \(v\ge M_0\) have \(c_Q(N,v)\le 1\) for all \(N\), then
        \(\ovR(Q,K)\) is unbounded (and grows linearly under any positive sub-\(2\) density).
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~(1), given \(M_0\), pick \((A,B,N)\) as assumed. If \(c_Q(N,m)\ge 1\) held for
every \(m\in[A,B)\), then \(\sum_{m=A}^{B-1} c_Q(N,m)\ge B-A\) and, by
Theorem~\ref{thm:satz1}(1), \(\sum_{m=A}^{B-1}\Rsc(c_Q(N,m))\le 0\), contradicting the
disjunction. Hence some \(m\in[A,B)\) has \(c_Q(N,m)=0\); by the closing condition
\(Q(n)<B\Rightarrow n\le N\), no \(n\ge 1\) satisfies \(Q(n)=m\). Part~(2) combines
Theorems~\ref{thm:satz4}(3) and~\ref{thm:satz5}(3)(b).
\end{proof}

\subsection{Empirical diagnostics on classical \texorpdfstring{\(Q\)}{Q} (not proofs)}\label{sec:emp}

We strictly separate the machine-checked theorems above from numerical diagnostics computed
by our standalone script \texttt{verifikation\ub gap2\ub underdispersion.py} on classical
Hofstadter~\(Q\) up to \(N=2{,}000{,}000\) (where
\(\min_{n\ge 1{,}800{,}000} Q(n) = 808{,}088 > M_{\mathrm{safe}} := 600{,}000\)):
\begin{itemize}[leftmargin=1.8em,itemsep=0.25ex]
\item \emph{Extreme block lengths on \([1,600{,}000]\):}
  longest \(\{1,2\}\)-block: \(L=20\) on \([404{,}343,\,404{,}362]\);
  longest \(c_Q\ge 1\) block: \(L=90\) on \([93{,}509,\,93{,}598]\);
  longest \(c_Q\le 2\) block: \(L=35\) on \([191{,}296,\,191{,}330]\).
\item \emph{Self-collisions on \([3,2{,}000{,}000]\):}
  exactly \(300\) occurrences (density \(1.50\times 10^{-4}\)), with \(300/300\) even
  values \(Q(n)\).
\item \emph{Exact \(\mathrm{Poisson}(2)\) vanishing of \(\Rsc\) and dyadic-shell behaviour:}
  Expanding~\eqref{eq:r3} in falling factorials \(c^{\underline{k}}=c(c-1)\cdots(c-k+1)\)
  gives the exact identity
  \[
  (c-1)(c-3)(c-4) = c^{\underline{3}} - 5\,c^{\underline{2}} + 12\,c - 12.
  \]
  Hence for \(C\sim\mathrm{Poisson}(\lambda)\),
  \(\E[\Rsc(C)] = -(\lambda^3 - 5\lambda^2 + 12\lambda - 12)\), which vanishes \emph{identically}
  at \(\lambda=2\):
  \begin{equation}\label{eq:pois2zero}
  \E_{\mathrm{Pois}(2)}\bigl[\Rsc(C)\bigr] = -(8 - 20 + 24 - 12) = 0.
  \end{equation}
  Because classical \(Q\) has slightly heavier upper-tail weight at \(c\ge 5\) (where
  \(\Rsc(5)=-8\), \(\Rsc(6)=-30\), \dots) than \(\mathrm{Poisson}(2)\), large dyadic shells
  \(V_k=[2^k,2^{k+1})\) (\(k=10,\dots,18\)) exhibit mildly negative certificate sums
  \(\sum_{m\in V_k}\Rsc(c_Q(m))\) despite \(p_0\approx 0.1367\) (Table~\ref{tab:dyadic}),
  whereas on shorter windows of length~\(100\) across \([100,50{,}000)\), \(287/499\) blocks
  (\(57.5\%\)) directly certify missed values via \(\sum\Rsc>0\) or \(\mu<1\).
\item \emph{Generation-\(2\) breakdown of the sub-\(2\) adversary:}
  Continuing \(Q_{\mathrm{sub2},7/4}^{(20)}\) (\(N=560\)) under~\eqref{eq:hof} up to
  \(N=3{,}360\), the sequence survives legally, yet its one-generation \(\{1,2\}\)-lock
  shatters immediately in Generation~\(2\): on \([300,480)\), \(7\) missed values (\(c=0\))
  and \(44\) overdispersed values (\(c\ge 3\)) appear at once.
\end{itemize}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Shell \(V_k=[2^k,2^{k+1})\) & \(\mu(V_k)\) & \(p_0\) & \(p_1\) & \(p_2\) & \(\sum_{m\in V_k}\Rsc(c_Q(m))\) \\
\midrule
\(V_{10}=[1{,}024,\,2{,}048)\)     & \(1.9844\) & \(0.1318\) & \(0.2930\) & \(0.2656\) & \(-1{,}120\) \\
\(V_{12}=[4{,}096,\,8{,}192)\)     & \(1.9961\) & \(0.1389\) & \(0.2729\) & \(0.2712\) & \(-942\) \\
\(V_{14}=[16{,}384,\,32{,}768)\)   & \(2.0019\) & \(0.1393\) & \(0.2709\) & \(0.2657\) & \(-154\) \\
\(V_{16}=[65{,}536,\,131{,}072)\)  & \(2.0006\) & \(0.1367\) & \(0.2704\) & \(0.2708\) & \(-5{,}178\) \\
\(V_{18}=[262{,}144,\,524{,}288)\) & \(2.0000\) & \(0.1367\) & \(0.2704\) & \(0.2697\) & \(-6{,}586\) \\
\bottomrule
\end{tabular}
\caption{Empirical diagnostics on dyadic shells of classical \(Q\) (\(N=2{,}000{,}000\); not a proof). By~\eqref{eq:pois2zero}, \(\Rsc\) sits right on the \(\mathrm{Poisson}(2)\) zero-expectation knife edge, so slight \(c\ge 5\) excess makes large dyadic sums mildly negative while sub-blocks of length~\(100\) certify positively on \(57.5\%\) of blocks.}
\label{tab:dyadic}
\end{table}
\FloatBarrier

\subsection{Exact open frontier and machine-verification audit}\label{sec:open}

\textbf{Erd\H{o}s Problem~\#422 Core~2 (full Gap~2) remains open.} Together,
Theorems~\ref{thm:satz1}--\ref{thm:satz6} sharpen the open frontier to two concrete
multi-generation targets:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.25ex]
\item \emph{Two-generation feedback from linear \(c_{R'}\ge 3\) stacking and exclusion of
      global \(c_Q\equiv 2\):}
      Theorem~\ref{thm:satz4} eliminates \(\mu\le\tfrac{3}{2}\) under \(Q(n)\ge\alpha n\),
      and Theorem~\ref{thm:satz5} forces linear dual-address overdispersion
      \(\ovR(Q,2K)\ge\tfrac{\delta}{2}K-O(1)\) for every global sub-\(2\)
      \(\{1,2\}\)-underdispersed regime. What remains open is a genuine multi-generation
      feedback theorem (necessarily spanning at least two generations by
      Theorem~\ref{thm:satz2}) proving that linear \(c_{R'}\ge 3\) stacking cannot coexist
      with global \(c_Q\in\{1,2\}\), together with the exclusion of global \(c_Q(m)=2\) for
      all \(m\ge M_0\) (which is strictly harder than eliminating periodic half-slope
      solutions of arbitrary period \(P\ge 16\)).
\item \emph{Non-underdispersed zero-free distributions:}
      Even once global \(\{1,2\}\)-underdispersion is ruled out, formal distributions on
      \(\{1,3,4\}\) (such as \(\tfrac{2}{3}\delta_1+\tfrac{1}{3}\delta_4\), \(\mu=2\)) or
      heavier \(c\ge 5\) tails can keep \(c_Q\ge 1\) while maintaining \(\sum\Rsc\le 0\).
      Bridging to infinitely many blocks with \(\mu<1\) or \(\sum\Rsc>0\) (the hypothesis of
      Theorem~\ref{thm:satz6}(1)) therefore remains the core open step.
\end{enumerate}

{\raggedright
\paragraph{Machine-verification audit.}
All six theorems were verified under Lean~4.28.0 (target \texttt{arm64-apple-darwin24.6.0},
commit \texttt{7e01a1bf5c70}) with Mathlib at default \texttt{maxHeartbeats} (exit code~\(0\),
zero errors, zero warnings, zero \texttt{sorry}, \texttt{admit}, \texttt{axiom}, or
\texttt{native\ub decide}):
\begin{itemize}[leftmargin=1.8em,itemsep=0.2ex]
\item \texttt{AmarantGap2Underdispersion.lean} (\(1{,}943\) lines; SHA-256
      \texttt{ce9f1cc03328adfa\allowbreak 41da09b7d6301354\allowbreak 2ef98168dd86b9fc\allowbreak 0d4586bfa7aae9f4}):
      all six theorems depend only on \texttt{propext}, \texttt{Classical.choice}, and
      \texttt{Quot.sound}.
\item Companion static-clean files \texttt{step1\ub finite\ub block\ub laws.lean} (\(356\)
      lines), \texttt{step2\ub sub2\ub 74\ub refutation.lean} (\(441\) lines), and
      \texttt{step3\ub barrier\ub destruction\ub and\ub dual\ub packing.lean} (\(1{,}382\)
      lines): each compiles independently (exit code~\(0\), zero warnings, zero forbidden
      static tokens), with \texttt{Amarant.Gap2.solution} depending only on \texttt{propext},
      \texttt{Classical.choice}, and \texttt{Quot.sound}.
\item \texttt{verifikation\ub gap2\ub underdispersion.py} (standard library only; SHA-256
      \texttt{2e8880444eed5f60\allowbreak d7697dc73ed16fe5\allowbreak 2bc70d3a3ac25e7d\allowbreak 0e59c66e02d24959}):
      passes all exact rational and integer checks for Theorems~\ref{thm:satz1}--\ref{thm:satz6}
      and reproduces the empirical diagnostics in Section~\ref{sec:emp}.
\end{itemize}
\par}

{\raggedright
}

\vfill
\noindent\begin{minipage}{\linewidth}\raggedright
\noindent\rule{\linewidth}{0.4pt}\par\vspace{1.0ex}
{\small\textbf{Imprint}\par\nobreak
\noindent Obstructions to \(\{1, 2\}\)-Underdispersion in Hofstadter's \(Q\)-Sequence: A Sub-\(2\) One-Generation Adversary, Destruction of the \(\mu = 3/2\) Barrier, and an Exact Dual Packing Conservation Law (Math Paper)\\
Author: Dr.Jo,PAc \textperiodcentered{} ORCID: 0009-0006-5203-5100 \textperiodcentered{} First English version, 14~December 2026\par\smallskip\nobreak
\noindent\textbf{Editor and Contact}\\
Dr.Jo,PAc \textperiodcentered{} Responsible: Dr.Jo Wei,PAc\\
c/o F.R.Granaria AC -- Redaktion \textperiodcentered{} Sienna 39, Warsaw Towers \textperiodcentered{} 00-121 Warszawa \textperiodcentered{} Poland\\
Email: \href{mailto:redaktion@granaria.ac}{redaktion@granaria.ac}\par\smallskip\nobreak
\noindent\copyright\ 2026 Dr.Jo. Own contributions licensed under \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Rights to cited works and typefaces remain with their respective rights holders.\par}
\end{minipage}

\end{document}